\documentclass[a4paper,11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,hmargin=24mm,top=21mm,bottom=22mm,includeheadfoot,
 headheight=13pt,headsep=6mm,footskip=8mm]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Universality of the Lipschitz-free space over L1[0,1]},
 pdfsubject={A counterexample to Question 1 of Cuth, Doucha and Wojtaszczyk},
 pdflang={en},bookmarksnumbered=true}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\F}{\mathcal F}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\Id}{\operatorname{Id}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\D}{\mathsf D}
\newcommand{\X}{L_1[0,1]}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexp}[1]{\href{https://hexagonmath.org/pdf/#1}{Hexagon #1}}
\title[Universality of the free space over $L_1$]{Universality of the Lipschitz-free space over $L_1[0,1]$}
\author[]{Samir Hamad}
\date{11 December 2026}
\email{hamad@math.uni-kiel.de}
\begin{document}
\begin{abstract}
We construct a counterexample to Question~1 of C\'uth, Doucha and
Wojtaszczyk. The Lipschitz-free space over $L_1[0,1]$ contains a
complemented copy of $C(2^{\mathbb N})$, although $c_0$ does not embed
bi-Lipschitzly into $L_1[0,1]$. The identity on $C(2^{\mathbb N})$
factors through the kernel of the barycentre map with product of norms
arbitrarily close to one. The embedding can be supported on a compact Cantor subset of $L_1[0,1]$. The proof couples pairs of independent signs
to represent a change of value on a binary tree. A translation estimate
for averaged differences makes the nonlinear part of this representation
summably small in the free space. In a separate result we show that
$\F(E)$ contains no isomorphic copy of $c_0$ whenever $E$ has the
Radon--Nikod\'ym property.
\end{abstract}
\maketitle

\section{The counterexample}

All Banach spaces are real. Write $\Delta=\{0,1\}^{\N}$ with the product topology
and $C(\Delta)$ for the space of real continuous functions with the supremum
norm. As usual $c_0$ is the space of null sequences with the supremum
norm, $\ell_\infty^n$ is $\R^n$ with that norm, and $\ell_1$ consists
of absolutely summable sequences with their sum norm. A Banach space is \emph{isomorphically universal} for separable
Banach spaces if each such space admits a bounded linear embedding into it
with bounded inverse on its range. A bi-Lipschitz embedding has upper and lower distance
bounds $b$ and $a$ with $0<a\le b<\infty$. Its distortion is the least
possible ratio $b/a$.

For a pointed metric space $(M,0)$, $\Lip_0(M)$ denotes the Banach space of
real Lipschitz functions vanishing at $0$ with norm the Lipschitz constant.
We write $\delta_x(f)=f(x)$ and
\[
       \F(M)=\overline{\Span}\{\delta_x:x\in M\}\subset\Lip_0(M)^* .
\]
In particular, $\delta_0=0$ and $\|\delta_x-\delta_y\|=d(x,y)$, by
testing against the distance to $y$ minus its value at $0$. A Lipschitz
map $H:M\to Y$ into a Banach space with $H(0)=0$ induces a linear map
$\widehat H:\F(M)\to Y$ with $\widehat H\delta_x=H(x)$ and
$\|\widehat H\|=\Lip(H)$. Indeed, testing finite sums against elements
of $B_{Y^*}$ gives the upper bound and differences of evaluations give
the reverse bound. This also identifies $\F(M)^*$ with $\Lip_0(M)$.
For $M=X$ a Banach space, the linearization of $x\mapsto x$ is the
\emph{barycentre map} $\beta_X:\F(X)\to X$. For $0\in A\subset M$ we
identify $\F(A)$ isometrically with its canonical subspace of $\F(M)$.
The scalar extension $x\mapsto\inf_{a\in A}(f(a)+\Lip(f)d(x,a))$ proves
this assertion.

\begin{theorem}\label{th:main}
Let $X=\X$. For every $\varepsilon>0$ there are a compact set
$0\in K\subset X$ homeomorphic to $\Delta$ and bounded linear operators
\[
 J:C(\Delta)\longrightarrow\F(X),\qquad
 P:\F(X)\longrightarrow C(\Delta)
\]
such that
\[
 PJ=\Id_{C(\Delta)},\qquad
 J(C(\Delta))\subset \F(K)\cap\ker\beta_X,\qquad
 \|P\|\,\|J\|\le 1+\varepsilon .
\]
Every bi-Lipschitz embedding of $\ell_\infty^n$
into $X$ has distortion at least $\sqrt{n/3}$.
\end{theorem}

Consequently $JP$ is a projection of norm at most $1+\varepsilon$.
The universality of $C(\Delta)$ and the metric obstruction are proved
in Section~\ref{sec:finish}. Since $X$ is separable and contains no
bi-Lipschitz copy of $c_0$, this answers \cite[Question~1]{CDW} negatively.
It also refutes the implication from a linear copy of $c_0$ in
$\F(X)$ to a bi-Lipschitz copy of $c_0$ in $X$.

\subsection*{Idea of the proof}
A function constant on the cylinders of a finite binary tree can be
reconstructed by recording its value at the leftmost branch and the
changes on passing to right children. For a sign-valued function each
change is $0$ or $\pm2$. We encode the function by a nonnegative density
of integral one in $X$. The variable $t\in\Delta$ selects the branch
to be tested. The variable $\omega\in[0,1]$ indexes the values of the
density. On the set of $\omega$ where the updated density is positive,
the two increments of the test on the active branch cancel or both
move in the prescribed direction. A separate family of signs indexes
the locations of the averages in the free space.

At each step one scalar component of the change of density depends
linearly on the data. The remainder belongs to the kernel of a functional
fixed before the new sign is chosen. We first spread the locations in
that kernel and then separate the two possible signs on a much smaller
scale. In the free norm the opposite remainders almost cancel.
The scalar component can still be recovered exactly by an absolute value.
The small errors affect only the upper estimate. The lower estimate
comes from a single left inverse on the entire tree.

\section{Averaged differences on finite-dimensional subspaces}
\label{sec:diff}

The results of this section hold in an arbitrary Banach space $X$.
Write $B_E$ for the closed unit ball of a normed space $E$.
For $z\in X$ let $\tau_z\delta_x=\delta_{x+z}-\delta_z$. This gives a
linear isometry of $\F(X)$ by linearization and composition with
$\tau_{-z}$. The map $z\mapsto\tau_z u$ is norm continuous for every
$u\in\F(X)$, first for finite sums and then by density. We also use
$\tau_z\mu$ for translation of a measure by $z$.

\begin{lemma}\label{lem:diff}
Let $E\subset X$ be finite dimensional and let $\mu$ be a compactly
supported probability on $E$ absolutely continuous with respect to
Lebesgue measure on $E$. For $v\in E$ the limit
\begin{equation}\label{eq:diff}
 \D(\mu,v)=\lim_{h\downarrow0}\int_E
                 \frac{\delta_{x+hv}-\delta_x}{h}\,d\mu(x)
\end{equation}
exists in $\F(X)$. The map $v\mapsto\D(\mu,v)$ is a linear isometry
into $\F(\supp\mu\cup\{0\})$ and $\beta_X\D(\mu,v)=v$.
If $Y$ is a Banach space and $H:X\to Y$ is Lipschitz with $H(0)=0$
and $H(x)=a+Ax$ on $\supp\mu$ for a linear $A:E\to Y$, then
\begin{equation}\label{eq:aff}
                    \widehat H\D(\mu,v)=Av .
\end{equation}
If $E'\subset X$ is a finite-dimensional subspace, $E\cap E'=\{0\}$, and $\nu$ is a compactly
supported absolutely continuous probability on $E'$, then for $v\in E$
\begin{equation}\label{eq:translate}
 \D(\mu*\nu,v)=\int_{E'}\tau_z\D(\mu,v)\,d\nu(z).
\end{equation}
Here convolution is the law of the sum of independent vectors. In
dimension zero we take the point mass at zero.
\end{lemma}

\begin{proof}
All vector integrals in \eqref{eq:diff} are Bochner integrals of continuous
maps on a compact set. Call the expression before taking the limit
$B_h(\mu,v)$. For a finite signed measure $\sigma$ of compact support,
$\|B_h(\sigma,v)\|\le\|\sigma\|_{\rm TV}\|v\|$, with total variation
defined as the mass of the variation measure. Translation of an
$L_1(E)$ density is continuous in $L_1$, as follows by approximation by
continuous functions of compact support. Subdivision into $l$ equal
parts gives
\[
 B_h(\mu,v)=\frac1l\sum_{k=0}^{l-1}
 B_{h/l}(\tau_{khv/l}\mu,v),\quad
 \|B_h(\mu,v)-B_{h/l}(\mu,v)\|
 \le \|v\|\sup_{0\le s\le h}\|\tau_{sv}\mu-\mu\|_{\rm TV}.
\]
Two positive parameters with rational ratio have a common subdivision.
Their difference in norm is thus bounded by the sum of the two error
bounds, or by twice the bound for the larger parameter. Continuity of
$B_h$ for $h>0$ extends the latter estimate to arbitrary parameters
(by approximating the smaller one from below). This proves the Cauchy
criterion. In particular, letting $l\to\infty$ in the subdivision bound gives
\[
 \|B_h(\mu,v)-\D(\mu,v)\|
 \le \|v\|\sup_{0\le s\le h}\|\tau_{sv}\mu-\mu\|_{\rm TV}.
\]
The identity
\[
 B_h(\mu,v+w)=B_h(\mu,v)+B_h(\tau_{hv}\mu,w)
\]
gives additivity, since replacing $\tau_{hv}\mu$ by $\mu$ in the
last term costs at most $\|w\|\,\|\tau_{hv}\mu-\mu\|_{\rm TV}=o(1)$.
The norm bound gives real linearity. The assertion
about $\beta_X$ follows directly from \eqref{eq:diff}. Since
$\|\beta_X\|\le1$, this also gives the reverse norm inequality.

Put $S=\supp\mu$. The mass of $\{x:x+hv\notin S\}$ is bounded by
$\|\tau_{hv}\mu-\mu\|_{\rm TV}$ and tends to zero. Removing this set
from the integral costs at most $\|v\|$ times its mass. The remaining
differences belong to $\F(S\cup\{0\})$ and their images under
$\widehat H$ equal $Av$ after division by $h$. This proves the support
assertion and \eqref{eq:aff}. Finally the product law has a density on
$E\oplus E'$. Fubini gives \eqref{eq:translate} for $B_h$ in place of
$\D$. The convergence under the integral is uniform in $z$ since
$\tau_z$ is isometric.
\end{proof}

We will translate averaged differences even in directions transverse
to the subspace supporting the measure. For $z\in X$ and $h>0$,
\[
 \|\tau_z\D(\mu,v)-\D(\mu,v)\|
 \le 2\|v\|\sup_{0\le s\le h}\|\tau_{sv}\mu-\mu\|_{\rm TV}
                +\frac{2\|z\|}{h}.
\]
Indeed, insert $B_h$ and its translate and use the preceding estimate.
Moving the two endpoints of a difference costs at most $2\|z\|$.
The right side can be made small uniformly for $\|v\|\le R$ by first
choosing $h$ small and then $\|z\|$ small, since all shifts $sv$ lie
in $hR B_E$. Only the first term uses translations of a density, and
those translations stay in $E$.

\begin{lemma}\label{lem:split}
Let $E,H\subset X$ be finite-dimensional subspaces with
$E\cap H=\{0\}$. Let $\mu$ be as in Lemma~\ref{lem:diff} on $E$.
Choose a nonzero $q\in H^*$, $p\in H$ with $q(p)=\|p\|=1$, and put
$L=\ker q\subset H$.
For any $\eta,\delta>0$ one can choose an absolutely continuous
probability $\nu$ on $L$ with compact support in $\delta B_L$ so that
the following holds for all sufficiently small $a>0$. Let $Z$ have a
fixed absolutely continuous probability law on $[1/2,1]$, and let
$\mu_b$ be the convolution of $\mu$, $\nu$ and the law of $baZp$,
where $b=\pm1$. Then, simultaneously for all
$(v,w)\in B_E\times B_H$, we have
\begin{equation}\label{eq:split}
 \left\|\E_b\D(\mu_b,v+bw)-\D(\mu,v)
       -q(w)\E_b\D(\mu_b,bp)\right\|\le\eta .
\end{equation}
The average in $b$ is uniform. The support of $\nu$ may be a product
of compact perfect nowhere dense sets in linear coordinates on $L$
when $\dim L>0$.
\end{lemma}

\begin{proof}
Choose the support of $\nu$ sufficiently close to zero that
$\|\D(\mu*\nu,v)-\D(\mu,v)\|\le\eta/3$ for $v\in B_E$, using
\eqref{eq:translate} and the uniform estimate above. Compact perfect nowhere
dense subsets of intervals with positive Lebesgue measure can be
obtained by removing a middle open interval at each binary subdivision
with summable relative lengths, for example $2^{-k-1}$ at round $k\ge1$.
Each surviving interval has positive remaining measure, and their
maximal lengths tend to zero. Normalized restrictions of Lebesgue
measure have full support on these sets. Products and rescaling give
the stated choice of $\nu$.

Write $\lambda=\mu*\nu$ and $u=w-q(w)p\in L$. The law $\lambda$ has
a density on $E\oplus L$. By \eqref{eq:translate}, for each
$y=v,u$ and each $b$,
\[
 \|\D(\mu_b,y)-\D(\lambda,y)\|
 \le \sup_{|s|\le a}\|\tau_{sp}\D(\lambda,y)-\D(\lambda,y)\|.
\]
Since $\|u\|\le 1+\|q\|$, the uniform estimate applied on $E\oplus L$
makes the right side at most $\eta/3$ for all the required $y$ once
$a$ is small enough. Here $\lambda$ has already been fixed. By linearity
and $\E_b[b]=0$, the vector inside the norm in \eqref{eq:split} equals
\[
 \begin{aligned}
 &\D(\lambda,v)-\D(\mu,v)\\
 &\quad+\E_b\big[\D(\mu_b,v)-\D(\lambda,v)\big]\\
 &\quad+\E_b\, b\big[\D(\mu_b,u)-\D(\lambda,u)\big].
 \end{aligned}
\]
Each term has norm at most $\eta/3$. No limit of $\D(\mu_b,p)$ as
$a$ decreases is required.
\end{proof}

\section{Two signs for one change of value}
\label{sec:signs}

\subsection{The data on the binary tree}
For a finite binary word $w$, including the empty word $\varnothing$,
write $[w]\subset\Delta$ for its cylinder and $t_w=w000\cdots$.
For $f\in C(\Delta)$ put
\[
 f_w=f(t_w),\qquad \theta_w(f)=\tfrac12(f_{w1}-f_w).
\]
Since $f_{w0}=f_w$, for $f$ depending only on its first $n$ bits we have
\begin{equation}\label{eq:tree}
  f=f_\varnothing\ind_\Delta+
           2\sum_{|w|<n}\theta_w(f)\ind_{[w1]} .
\end{equation}
This follows by telescoping on each branch. Order the words by length
and then lexicographically. Fix an integer $m\ge1$. Assign to each
word $w$, in this order, a block of $2m$ consecutive indices starting
with index $1$ for the first block. Write $w(j)$ for the word of index
$j\ge1$, $A_j=[w(j)1]$, and $\theta_j(f)=\theta_{w(j)}(f)$.
Each block consists of $m$ successive pairs. Index $0$ is reserved for
the initial value.

\subsection{The probability space and the sign histories}
Use the independent fair signs $r_0,r_1,\ldots$ given by the successive
binary digits of $\omega\in[0,1]$ with Lebesgue measure. Null sets of
ambiguous expansions are immaterial. Denote integration in $\omega$ by
$\E_\omega$. Put $E_{-1}=\R\ind$ and let $E_j$ be the space of functions
of $r_0,\ldots,r_j$ with the $L_1$ norm. For $j\ge0$ put
\[
 H_j=r_j E_{j-1},\qquad E_j=E_{j-1}\oplus H_j .
\]
Indeed one can take the half-sum and the half-difference in the last
bit. These subspaces $H_j$ are mutually orthogonal under the integral
pairing, and each is orthogonal to $E_{j-1}$. An element $q$ of $H_j$
also acts on $X$ by $q(x)=\E_\omega(qx)$ with norm $\|q\|_\infty$.

Use a separate sequence of signs $b_0,b_1,\ldots$, which we call the
history. A prefix $s=(b_0,\ldots,b_{j-1})$ has length $j$ and $sb$
denotes concatenation. Averages over histories are uniform. In the
following construction the functions of $\omega$ are defined for
\emph{every} fixed history. In particular integration in $\omega$ never
averages out any of the $b_i$.

\subsection{Bounded functions for testing the embedding}
For $t\in\Delta$ start with $q_0=r_0$ and $g_0(t)=b_0r_0$.
For each of the designated pairs $i,i+1$ in a block define
\begin{align}
 B_i&=\{\omega: |g_{i-1}(t)(\omega)|\le1\},\qquad t\in A_i,
       \label{eq:gate}\\
 q_i&=r_i\ind_{B_i},\qquad q_{i+1}=r_{i+1}\ind_{B_i},\nonumber\\
 g_j(t)&=g_{j-1}(t)+m^{-1}\ind_{A_j}(t)b_jq_j,
                       \qquad j=i,i+1 .\label{eq:g}
\end{align}
The expression in \eqref{eq:gate} is independent of $t\in A_i$,
because each earlier cylinder contains $A_i$ or is disjoint from it.
Both members of a pair use the same set $B_i$. The functional
$q_j=q_j(s)$ belongs to $H_j$ and depends only on the signs before $j$.
It does not depend on $f$.

For every $t$ and history,
\begin{equation}\label{eq:bound}
                   \|g_j(t)\|_\infty\le 1+2/m .
\end{equation}
Indeed, at the start of a pair a value outside $[-1,1]$ is unchanged
for the pair, while a value inside moves by at most $2/m$. This also
bounds the intermediate value. For a fixed prefix ending at $j$, the same bound holds
with $b_j$ replaced by any number in $[-1,1]$, by convexity.

\subsection{Positive densities for the upper bound}
For the upper estimate we first consider a locally constant
$f:\Delta\to\{-1,1\}$. Define
\[
 V_0(f)=1+f_\varnothing b_0 r_0.
\]
For each pair $i,i+1$ write $\theta=\theta_i(f)=\theta_{i+1}(f)$.
If $\theta\ne0$, set
\begin{equation}\label{eq:flip}
       V_j(f)=V_{j-1}(f)(1+b_j r_j\theta),
                           \qquad j=i,i+1 .
\end{equation}
If $\theta=0$, set
\begin{equation}\label{eq:hold}
       V_i(f)=V_{i-1}(f),\qquad
       V_{i+1}(f)=V_i(f)(1-b_i r_i b_{i+1} r_{i+1}).
\end{equation}
In the second case, the first bit is free and the second enforces
cancellation. Every factor is nonnegative with conditional mean one
in the fresh bit $r_j$. Thus $V_j(f)\in E_j$ has $L_1$ norm one for
each history. For $j\ge1$ write
\begin{equation}\label{eq:increment}
       V_j(f;sb)=V_{j-1}(f;s)+b W_j(f;s),
                  \qquad W_j(f;s)\in H_j.
\end{equation}
The coefficient $W_j$ is independent of the new sign $b$. This holds
even at the second index of \eqref{eq:hold}.

\begin{lemma}\label{lem:couple}
For every $j\ge1$ and every history $s$ of length $j$, the functional
$q_j(s)$ has norm one and
\begin{equation}\label{eq:moment}
               q_j(s)(W_j(f;s))=\theta_j(f)
\end{equation}
for every locally constant sign function $f$.
\end{lemma}

\begin{proof}
Fix $f$ and a history, extending it if necessary. The sets
$T_j=\{\omega:V_j(f)(\omega)>0\}$ decrease with $j$. We claim that
after any initial collection $\mathcal W$ of complete blocks, at the
last index $j$ reached, the following identity holds on $T_j$ for every $t$.
\[
 g_j(t)=f_\varnothing+
            2\sum_{u\in\mathcal W}\theta_u(f)\ind_{[u1]}(t).
\]
For $\mathcal W=\varnothing$ take $j=0$, when positivity forces
$b_0 r_0=f_\varnothing$. Suppose the formula holds just before the
block for $w$. For $t\in[w1]$ the sum uses precisely those strict
ancestors of $w$ at which the path turns right. It telescopes to give
$g_j(t)=f_w$ on $T_j$. All previously treated nonancestors have
cylinders disjoint from $[w1]$.

More precisely, after $l$ pairs of this block the value on $[w1]$
on the remaining positive set is
\begin{equation}\label{eq:path}
                f_w+\frac{l}{m}(f_{w1}-f_w),\qquad 0\le l\le m .
\end{equation}
If this holds just before a pair, the value is in $[-1,1]$, so $B_i$
contains the entire positive set at that point. For $\theta\ne0$,
\eqref{eq:flip} forces $b_j r_j=\theta$ at both steps on the surviving
set, giving an increment $2\theta/m$. For $\theta=0$,
\eqref{eq:hold} forces $b_i r_i+b_{i+1}r_{i+1}=0$ there. This proves
\eqref{eq:path}, completing the induction since the last value is
$f_{w1}$. Outside $[w1]$ the block leaves $g$ unchanged.

In particular each $B_i$ has positive measure, as the density before
the pair has integral one. Consequently $\|q_j\|_\infty=1$.
In \eqref{eq:flip} we have $W_j=\theta r_j V_{j-1}$, and hence
$q_j(W_j)=\theta\E_\omega(\ind_{B_i}V_{j-1})=\theta$ at either step.
In \eqref{eq:hold} the first coefficient is zero. At the second step
\[
 q_{i+1}(W_{i+1})
       =-b_i\E_\omega(\ind_{B_i}V_{i-1}r_i)=0,
\]
because $\ind_{B_i}V_{i-1}$ is measurable with respect to
$r_0,\ldots,r_{i-1}$ and $r_i$ has conditional mean zero.
This is where fixing the set before the pair matters.
\end{proof}

For every index, including $0$, we may therefore use
\begin{equation}\label{eq:p}
             p_j(s)=\frac{q_j(s)}{\E_\omega q_j(s)^2}\in H_j,
       \qquad \|p_j(s)\|_1=q_j(s)(p_j(s))=1 .
\end{equation}
Here $q_j$ takes only the values $0,1,-1$. In particular $p_0=r_0$.
The norm of the restriction of $q_j$ to $H_j$ is also one.

\section{A coherent linear operator}
\label{sec:operator}

Fix $\gamma>0$ and choose numbers $\eta_j>0$ for $j\ge1$ with
$\sum_j\eta_j\le\gamma$. Choose $0<\rho<1$ so that
$2\rho/(1-\rho)\le\gamma$. We will choose $a_0=1$ and
$0<a_j\le\rho a_{j-1}$, $j\ge1$. All these choices and every measure
below are independent of the particular function to be embedded.

\subsection{The measures}
Let $\mu_\varnothing$ be a probability on $E_{-1}$ given by normalized
Lebesgue measure on a compact perfect nowhere dense subset of
$[0,1]\ind$ containing zero in its support. Let $Z$ have the analogous
law on a compact perfect nowhere dense subset of $[1/2,1]$ of positive
measure, with that subset as its support. Use the construction in Lemma~\ref{lem:split}. For each sign
$b_0$, let $\mu_{(b_0)}$ be the law of $x+b_0a_0Zp_0$ with
$x\sim\mu_\varnothing$ independent of $Z$. These measures have densities
on $E_0$.

Suppose $\mu_s$ is defined on $E_{j-1}$ for every history $s$ of
length $j\ge1$. For each such $s$ apply Lemma~\ref{lem:split} with
\[
 E=E_{j-1},\quad H=H_j,\quad q=q_j(s)|_{H_j},\quad p=p_j(s),
 \quad\mu=\mu_s,\quad \eta=\eta_j,\quad\delta=2^{-j}.
\]
For each locally constant sign function $f$ the pair $(V_{j-1}(f;s),W_j(f;s))$
belongs to $B_{E_{j-1}}\times B_{H_j}$. Indeed, by \eqref{eq:increment},
$W_j$ is half the difference of two densities of norm one. Thus one
choice of $\nu_s$ works for all $f$. Take it with the product
support in the lemma. Once these choices have been made for all $2^j$
histories, choose a single $a_j>0$ small enough for every estimate in
the lemma and with $a_j\le\rho a_{j-1}$. Define $\mu_{sb}$ to be the
law of
\begin{equation}\label{eq:position}
                x+y+b a_j Z p_j(s),\qquad
                x\sim\mu_s,\quad y\sim\nu_s ,
\end{equation}
using independent variables. The direct sum of the old subspace, the
kernel in $H_j$, and $\R p_j(s)$ is $E_j$, so each $\mu_{sb}$ has a
density there. This completes the recursion. The order of choices
allows arbitrary dependence of the intermediate estimates on the
dimension, the past history and the previous scales.

\subsection{Upper estimate and compatibility}
In expressions indexed by $j$ write $s=(b_0,\ldots,b_{j-1})$,
$b=b_j$, and average over the $2^{j+1}$ choices of $sb$. Put
\[
 U_j=\E_{s,b}\D(\mu_{sb},b p_j(s))\qquad (j\ge0),
 \qquad
 S_j(f)=\E_{s,b}\D(\mu_{sb},V_j(f;sb))
\]
with $S_j$ defined for sign functions only. Lemma~\ref{lem:diff} gives
$\|S_j(f)\|\le1$. For $j\ge1$, Lemma~\ref{lem:split} together with
\eqref{eq:increment} and \eqref{eq:moment} gives
\begin{equation}\label{eq:coherent}
       \|S_j(f)-S_{j-1}(f)-\theta_j(f)U_j\|\le\eta_j .
\end{equation}
Indeed, the old term at fixed $s$ is
$\D(\mu_s,V_{j-1}(f;s))$ and averaging it over $s$ gives exactly
$S_{j-1}(f)$. At the root
\[
 S_0(f)=\E_b\D(\mu_{(b)},\ind)+ f_\varnothing U_0 .
\]
Define, for arbitrary $f\in C(\Delta)$,
\[
            J_Nf=f_\varnothing U_0+\sum_{j=1}^N\theta_j(f)U_j .
\]
This operator is linear. For sign functions, applying
\eqref{eq:coherent} to $f$ and $-f$ and subtracting gives
\begin{equation}\label{eq:upper}
 \left\|J_Nf-\frac{S_N(f)-S_N(-f)}2\right\|\le\sum_{j=1}^N\eta_j,
 \qquad \|J_Nf\|\le1+\gamma .
\end{equation}
The antisymmetrization removes the common root term. On a fixed finite
cylinder partition the unit ball is the convex hull of its sign
functions. Thus $\|J_Nf\|\le(1+\gamma)\|f\|_\infty$ for all locally
constant $f$, and by uniform density for all continuous $f$.

If $f$ depends on its first $n$ bits, then $\theta_w(f)=0$ whenever
$|w|\ge n$. Thus $J_N f$ is constant for $N\ge 2m(2^n-1)$.
Every locally constant $f$ has such an $n$ by compactness.
The eventual value defines a linear
operator extending uniquely to
\[
          J:C(\Delta)\longrightarrow\F(X),\qquad \|J\|\le1+\gamma .
\]
In fact $J_Nf\to Jf$ in norm for every $f$. For a locally constant
approximation $h$ to $f$, once $J_Nh=Jh$ we have
$\|J_Nf-Jf\|\le 2(1+\gamma)\|f-h\|_\infty$. Since the vector $p_j(s)$ is fixed before
$b$ is chosen, $\beta_XU_j=\E_{s,b} b p_j(s)=0$. Hence
$\beta_XJ=0$.

\subsection{Compact support}
Write $K_s=\supp\mu_s$ and $K=\overline{\bigcup_s K_s}$, including the
empty history. These supports are compact and are precisely the sums
of the indicated supports in \eqref{eq:position} and at the root, by
independence and compactness. For $j\ge1$ the increment of any point
at stage $j$ has norm at most $2^{-j}+a_j$. Their sum is finite.
Truncating past stage $N$ therefore places the whole union within
$\sum_{j>N}(2^{-j}+a_j)$ of a finite union of compact sets. Total
boundedness and completeness prove compactness of $K$.
Lemma~\ref{lem:diff} gives $J(C(\Delta))\subset\F(K)$.

We record why $K$ is a Cantor space. Each $K_s$ is a finite product
of compact sets with clopen bases, transported by an injective affine
map in independent directions. It has no isolated points, already
because of the initial coordinate in $E_{-1}$. Two distinct finite
histories give disjoint sets. At their first different sign $j$ the
common functional $q_j$ reads $b_j a_j Z$ and ignores every other
level. For a missing sign at the end of a shorter history the reading
is zero. Thus different signs or a missing sign separate the sets.
The conditional expectation onto $E_N$ maps $K$ onto the finite
disjoint union of the $K_s$ of length at most $N+1$, since it just
truncates further increments. Indeed the conditional expectation of
$H_j$ onto $E_N$ vanishes for $j>N$ for each fixed history, and the
finite union is closed. These projections converge uniformly
to the identity on $K$ by the tail estimate. Pulling back clopen sets
from the finite unions gives a clopen basis on $K$. Indeed, take the
uniform truncation error smaller than a third of any prescribed radius
and a clopen neighborhood of the projected point of smaller diameter
than that third. No point of $K$ is isolated, since the union of the
perfect sets $K_s$ is dense.

For completeness, any nonempty compact metric space with a clopen
basis and no isolated points is homeomorphic to $\Delta$. Partition
it into nonempty clopen sets by successive binary splits. At the
$k$th round first choose, inside each current piece, a finite clopen
partition of mesh below $2^{-k}$ by compactness and disjointification.
Realize each such partition by finitely many binary splits and extend
shorter paths by further splits to one common depth. This is possible
since every nonempty clopen set contains at least two points. Infinite
binary paths then determine unique points by nested compactness and
vanishing mesh, giving a continuous bijection from $\Delta$, hence a
homeomorphism.

\section{An exact left inverse}
\label{sec:inverse}

We construct a $C(\Delta)$-valued Lipschitz function on the union
of the supports indexed by finite histories. If $x\in K_s$ and $s=(b_0,\ldots,b_N)$, use
the functionals $q_j$ determined by its prefixes and put
\begin{equation}\label{eq:read}
  R(x)(t)=|q_0(x)|+
       \frac1m\sum_{j=1}^N\ind_{A_j}(t)|q_j(x)|.
\end{equation}
Put $R=0$ on $K_\varnothing$. For each $j\le N$ the direct sum
construction and orthogonality give
\begin{equation}\label{eq:readout}
          q_j(x)=b_j a_j z_j,\qquad 1/2\le z_j\le1 .
\end{equation}
Indeed $q_j$ annihilates the older coordinates, the kernel coordinate
at step $j$, and all later increments. It evaluates to one on $p_j$.
For fixed $s$ the function in \eqref{eq:read} is therefore the
restriction of the linear map
\begin{equation}\label{eq:readlinear}
          x\longmapsto \big(t\mapsto \E_\omega[g_N(t)x]\big)
                         \quad\text{from }X\text{ to } C(\Delta).
\end{equation}

\begin{lemma}\label{lem:read}
The map $R$ has Lipschitz constant at most $L=1+2/m+\gamma$.
It extends to a pointed map $\widetilde R:X\to C(\Delta)$ with the
same bound.
\end{lemma}

\begin{proof}
For two empty histories $R$ vanishes. For equal nonempty histories the estimate follows from \eqref{eq:readlinear}
and \eqref{eq:bound}. Otherwise let $k$ be the first sign where the
histories of $x,x'$ differ, counting a missing sign as a discrepancy.
Their prefixes before $k$ agree, so the same $q_k$ applies to both.
In case of a missing sign the corresponding value of $q_k$ is zero.
Hence \eqref{eq:readout} gives
\[
                    \|x-x'\|_1\ge |q_k(x-x')|\ge a_k/2 .
\]
For fixed $t$, the difference through index $k$ in \eqref{eq:read}
is the evaluation on $x-x'$ of the common prefix functional with
the last sign replaced by a number in $[-1,1]$. Indeed, use
\[
            \lambda=\frac{|q_k(x)|-|q_k(x')|}{q_k(x)-q_k(x')}.
\]
For $k=0$ this functional is $\lambda r_0$. Otherwise it is
$g_{k-1}(t)+m^{-1}\ind_{A_k}(t)\lambda q_k$. By convexity and
\eqref{eq:bound} its norm is at most $1+2/m$. At any later $j$ the
two summands are both in $[0,a_j/m]$, including absent summands.
Their total difference is bounded by
\[
              \sum_{j>k}a_j/m\le \frac{\rho a_k}{m(1-\rho)}
                         \le\gamma \|x-x'\|_1 .
\]
This proves the estimate and gives a continuous extension to $K$.

For $x\in X$ define
\[
            \widetilde R(x)(t)=
            \inf_{y\in K}\{R(y)(t)+L\|x-y\|_1\}.
\]
The scalar extensions agree with the prescribed data and are uniformly
$L$-Lipschitz. To check continuity in $t$, note that $R(K)$ is a
compact subset of $C(\Delta)$ and hence equicontinuous, as is seen by
taking a finite uniform net. The difference of the two infima at
$t,t'$ is bounded by $\sup_{y\in K}|R(y)(t)-R(y)(t')|$.
Finally $0\in K_\varnothing$ and $R(0)=0$.
\end{proof}

Take $P=\widehat{\widetilde R}$. From \eqref{eq:aff} and
\eqref{eq:readlinear}, evaluated on the support at the very step when
$U_j$ was defined, we obtain
\begin{equation}\label{eq:recover}
            PU_0=\ind_\Delta,\qquad PU_j=m^{-1}\ind_{A_j}
                         \quad (j\ge1).
\end{equation}
In fact the term with $q_j$ contributes $b_j^2 q_j(p_j)=1$ before
the factor $1/m$, and every earlier functional annihilates $p_j$.
At $j=0$ there is no factor $1/m$.

To check compatibility explicitly, let $t|n$ be the first $n$ bits
of $t$, set $\Pi_n f(t)=f(t_{t|n})$ and let $N_n=2m(2^n-1)$.
The function $\Pi_n f$ has the same values as $f$ at every $t_w$
with $|w|\le n$, and its coefficients vanish for $|w|\ge n$.
As each block has $2m$ indices, \eqref{eq:tree} and \eqref{eq:recover}
give
\[
             P J_{N_n}f=\Pi_n f,\qquad J_{N_n}f=J\Pi_n f .
\]
Uniform continuity gives $\Pi_n f\to f$ uniformly. Passing to the
limit proves $PJ=\Id$.
In particular
\[
  \frac{\|f\|_\infty}{1+2/m+\gamma}\le \|Jf\|
                         \le (1+\gamma)\|f\|_\infty .
\]
Choose $\gamma>0$ sufficiently small and then $m$ sufficiently large
that $(1+\gamma)(1+2/m+\gamma)\le1+\varepsilon$. This proves the
factorization assertion of Theorem~\ref{th:main}. Moreover,
$Q_n=J_{N_n}P$ are finite-rank projections on $\F(X)$ of norm at most
$1+\varepsilon$. They converge strongly to $JP$ and satisfy
$Q_nQ_l=Q_{\min(n,l)}$, since $\Pi_n\Pi_l=\Pi_{\min(n,l)}$.

\section{Universality and the metric obstruction}
\label{sec:finish}

We include the two remaining arguments to make the counterexample
independent of results on nonlinear embeddings.

\begin{lemma}
Every separable real Banach space $Y$ embeds linearly isometrically
into $C(\Delta)$.
\end{lemma}
\begin{proof}
The dual unit ball $B$ with the topology of pointwise convergence on
$Y$ is compact metrizable. Indeed the evaluations on a countable dense
subset of the unit ball of $Y$ identify it with a closed subset of the
countable product $[-1,1]^\N$. A coordinatewise limit extends uniquely
by the common Lipschitz bound to the ball, and evaluation on any fixed
$y\in Y$ then converges by approximation and scaling. The resulting
pointwise limit is linear and has norm at most one. The same argument
shows that the evaluation coordinates induce the asserted topology.

There is a continuous surjection $\pi:\Delta\to B$. Starting with $B$,
cover each compact piece at round $k$ by finitely many nonempty compact
subsets of diameter at most $2^{-k}$ in a compatible metric. Use a
finite block of new bits long enough to index the children of every
piece at that round, repeating children as needed. Nested compactness
and vanishing diameters give a continuous map onto $B$. The map
$y\mapsto(t\mapsto\pi(t)(y))$ is an isometry by Hahn--Banach.
\end{proof}

\begin{lemma}\label{lem:metric}
Suppose $F:\ell_\infty^n\to L_1[0,1]$ satisfies
\[
 a\|x-y\|_\infty\le\|F(x)-F(y)\|_1\le b\|x-y\|_\infty
                         \qquad (x,y\in\R^n)
\]
with $0<a\le b$. For independent fair signs $\epsilon_1,\dots,\epsilon_n$
define
\[
         \kappa_n=\E\Big|\sum_{i=1}^n\epsilon_i\Big|.
\]
Then $b/a\ge\kappa_n\ge\sqrt{n/3}$, and some linear embedding
attains distortion $\kappa_n$.
\end{lemma}
\begin{proof}
For each $\delta>0$ convolve $F$ on $\R^n$ with a nonnegative smooth
probability density supported in $\delta B_{\ell_\infty^n}$. The
result $G$ is smooth, $b$-Lipschitz, and $\|G(x)-F(x)\|_1\le b\delta$.
These are Bochner integrals on compact sets. Smoothness follows by
differentiating the kernel, using local boundedness of $F$.
Integration along each coordinate line in the unit cube, followed
by integration in the other variables, yields
\begin{equation}\label{eq:metriclo}
 \int_{[0,1]^n}\|\partial_iG(x)\|_1\,dx\ge a-2b\delta .
\end{equation}

For $c\in\R^n$ put $\Phi(c)=\E|\sum_i\epsilon_i c_i|$. By sign
invariance $\Phi(c)=\Phi(|c|)$, where the absolute value is taken
coordinatewise. Averaging all permutations of $|c|$ and using
convexity gives $\Phi(c)\ge (\kappa_n/n)\sum_i|c_i|$. Hence for any
$u_1,\ldots,u_n$ in a scalar $L_1$ space,
\[
 \E_\epsilon\Big\|\sum_i\epsilon_i u_i\Big\|_1
 \ge \frac{\kappa_n}{n}\sum_i\|u_i\|_1
\]
by integration. Apply this with $u_i=\partial_iG(x)$. The left side
is at most $b$ since $\|DG(x)\|_{\ell_\infty^n\to L_1}\le b$.
Integrating over the cube gives $b\ge \kappa_n(a-2b\delta)$ by
\eqref{eq:metriclo}, and letting $\delta\downarrow0$ gives $b/a\ge \kappa_n$.

Equality is attained by $x\mapsto\sum_{i=1}^n x_i r_i$. Testing against
$r_j$ gives the lower bound $|x_j|$ for each $j$. Convexity and the
values at the vertices of the cube give the upper bound $\kappa_n\|x\|_\infty$.
Finally $Z=\sum_{i=1}^n\epsilon_i$ satisfies $\E Z^2=n$ and
$\E Z^4=3n^2-2n$. H\"older's inequality yields
$n\le(\E|Z|)^{2/3}(\E Z^4)^{1/3}$, whence $\kappa_n\ge\sqrt{n/3}$.
\end{proof}

The subspaces of $c_0$ supported on the first $n$ coordinates are
isometric to $\ell_\infty^n$. A single bi-Lipschitz embedding of $c_0$
would give constants $a,b$ independent of $n$, contradicting
Lemma~\ref{lem:metric}. This completes the proof of Theorem~\ref{th:main}.
\hfill$\square$

\section{Further consequences of the construction}\label{sec:further}

\subsection{Barycentres and the dual operator}
The construction gives an embedding in $\ker\beta_X$ with an exact
left inverse on all of $\F(X)$. In particular $J^*:\Lip_0(X)\to
C(\Delta)^*$ has the weak-star to weak-star continuous linear right
inverse $P^*$. For $t\in\Delta$, the point mass at $t$ is lifted by
$x\mapsto\widetilde R(x)(t)$. The simultaneous lifting of all these
point masses, even by one adjoint, is compatible with the metric
obstruction in Lemma~\ref{lem:metric}.

There is also a general observation about the kernel. For a nonzero
Banach space $Y$ let $B=B_Y$ and choose $\|z\|\ge4$. The map
$L:\F(B)\to\F(Y)$ defined by
\[
                    L\delta_x=\delta_x-\delta_{z+x}+\delta_z
\]
has range in $\ker\beta_Y$ and norm at most two. In fact $\|Lu\|=2\|u\|$.
For $f\in B_{\Lip_0(B)}$ set the test equal to $f$ on $B$ and to
$-f(\cdot-z)$ on $z+B$. Its oscillation across the two sets is at most
two and their separation is at least two, so it extends to $Y$ with
Lipschitz constant at most one. Its pairing with $L\delta_x$ is $2f(x)$.
The reverse inequality follows by the triangle inequality. Thus Kaufmann's isomorphism
$\F(Y)\simeq\F(B_Y)$ \cite[Corollary~3.3]{Kau} also gives
$\F(Y)\hookrightarrow\ker\beta_Y$. This observation is independent
of the proof above.

\subsection{What distinguishes the example}
Fix $K,J,P$ as constructed for a given $\varepsilon$ in
Theorem~\ref{th:main}. Suppose $h:K\to M$ has bi-Lipschitz bounds
$a,b$, where $M$ is a pointed metric space. Then the identity on
$C(\Delta)$ factors through
$\F(M)$ with product of norms at most $(1+\varepsilon)b/a$.
Indeed, $H(h(x))=R(x)$ defines an $L/a$-Lipschitz map on the compact
image $h(K)$. The scalar extension and equicontinuity argument in
Lemma~\ref{lem:read} gives an extension $H_1:M\to C(\Delta)$ with
the same bound. Let $T:\F(K)\to\F(M)$ be induced by
$x\mapsto\delta_{h(x)}-\delta_{h(0)}$, and let $U$ be the linearization
of $H_1-H_1(0_M)$. Then $\|T\|\le b$, $\|U\|\le L/a$ and
$UT\delta_x=R(x)-R(0)=P\delta_x$ for $x\in K$. Thus $UTJ=\Id$.
In particular $\F(M)$ is universal. This applies whenever $M$ is
a Banach space containing an isomorphic copy of $\X$.

Although
$\X$ has no bi-Lipschitz copy of $c_0$, its dual contains $\ell_1$
isometrically via the sequence $(r_j)$, since every finite sign pattern
has positive probability. The exclusion criterion of \cite[Theorem~3.1
and Corollary~3.2]{HV} is therefore consistent with the example.

\subsection{Where uniformity enters}
The vectors $V_j$ are nonlinear functions of the signs of the input.
Only the moments \eqref{eq:moment} are used as linear coefficients.
A zero change of value still requires the second update
in \eqref{eq:hold}. Omitting it would destroy \eqref{eq:path} at the
end of the pair. The kernel law at a given history is chosen before the
normal scale. Reversing that order would give no reason for the
two residual terms in Lemma~\ref{lem:split} to cancel in norm.
Finally, \eqref{eq:recover} tests each fixed vector $U_j$ on its
own support. The passage to the full tree only uses density and
boundedness. No convergence of the positive densities, no linear
choice of transport plans and no compactness of a ball in $\F(X)$
are required.

\subsection{The interval and point masses}
For a direct version with $C[0,1]$ we give the elementary averaging
argument behind Milyutin's lemma (see \cite{AA}). Starting with
$I_\varnothing=[0,1]$, let $I_{w0}$ and $I_{w1}$ be the left and
right closed two-thirds of $I_w$. Intersecting along branches gives a
continuous surjection $\pi:\Delta\to[0,1]$. Assign continuous weights
$p_\varnothing=1$, $p_{w0}=p_w\chi_w$, $p_{w1}=p_w(1-\chi_w)$,
where $\chi_w$ equals one up to the left endpoint of the overlap, zero
from its right endpoint on, and interpolates linearly between them.
Then $p_w\ge0$ is supported on $I_w$. The rule $B\ind_{[w]}=p_w$
defines a contraction $B:C(\Delta)\to C[0,1]$, by consistency under
refinement and density. For $A f=f\circ\pi$ one has $BAf=f$.
Indeed, approximate $Af$ on level $n$ by the values of $f$ at one
chosen point of each $I_w$. Both the error before applying $B$ and
the error of the weighted average from $f$ are bounded by the modulus
of continuity of $f$ at $(2/3)^n$.
Thus $JA$ and $BP$ have the same product bound and $(BP)(JA)=\Id$.
Taking adjoints gives a weak-star continuous linear lifting of all
finite signed regular Borel measures on $[0,1]$ through $(JA)^*$.

\section{A separate obstruction via oriented transport}
\label{sec:rnp}

The proof of the next theorem is independent of the counterexample. It develops the
sign averaging in \cite[Section~3]{HV}. We retain the direction of
each transported segment. This gives a vector measure whose values
can be shown to belong to the original space. This distinction allows
a second use of the method, through the Radon--Nikod\'ym property.

A closed subspace $D\subset E^*$ is \emph{norming} if
$\sup_{d\in B_D}|d(x)|\ge c\|x\|$ for all $x\in E$ and some $c>0$.
We use the vector measure definition of the Radon--Nikod\'ym property
(RNP). Every countably additive $E$-valued measure of bounded variation
absolutely continuous with respect to a finite positive measure admits
a Bochner integrable density with respect to that measure.

\begin{theorem}\label{th:positive}
Let $E$ be a Banach space. Either of the following hypotheses implies
that $c_0$ does not embed linearly isomorphically into $\F(E)$.
\begin{enumerate}
\item $E$ has the RNP.
\item $E^*$ has a closed norming subspace $D$ containing no copy of
$\ell_1$.
\end{enumerate}
\end{theorem}

The second assertion with $D=E^*$ is the criterion of \cite{HV}.
For $E=\ell_1$ one can take $D=c_0$, giving a negative answer to
\cite[Question~4]{CDW}. Condition (2) applies to every reflexive $E$, since $E^*$ is then reflexive and cannot contain $\ell_1$. For a separable dual $E=Z^*$ of a Banach space $Z$ take $D=Z$ canonically, since an $\ell_1$ subspace of $Z$ would make $\ell_\infty$ a quotient of $E$ by Hahn--Banach. There is no RNP obstruction for
$\X$. For example the vector measure $A\mapsto\ind_A$ on $[0,1]$
has variation Lebesgue measure. A Bochner density $v(t)$ would satisfy
$\int_I v(t)(s)\,ds=\ind_I(t)$ for almost all $t$ simultaneously for
all dyadic intervals $I$, by applying the corresponding integration
functionals. Shrinking such intervals to $t$ contradicts absolute
continuity of the integral of $v(t)\in L_1$.

\begin{proof}
\emph{Reduction and tests.}
By compact reduction \cite[Theorem~2.11]{ANPP}, if $M$ is complete
and $U\subset\F(M)$ is a closed subspace containing no copy of
$\ell_1$, then $U$ embeds isomorphically in $\F(A)$ for some compact
$A\subset M$. Apply this to a putative copy of $c_0$ in $\F(E)$.
Every subspace of $c_0$ has separable dual by Hahn--Banach, whereas
$\ell_1^*$ is nonseparable. We can enlarge the compact set to
its closed convex hull with zero, denoted by $C$. It remains compact,
since the closed hull lies within distance $r$ of the compact convex
hull of a finite $r$-net of the generating set, for every $r>0$. By summably small perturbations
of the images of the unit vectors there are finitely supported
$u_i\in\F(C)$ with
\[
  a\max_i|b_i|\le\Big\|\sum_i b_i u_i\Big\|\le B\max_i|b_i|
\]
for finite scalar families and constants $a>0$, $B\ge1$. Indeed an
error of total norm $e$ changes either bound by at most $e\max_i|b_i|$.
Extend the coordinate functionals by Hahn--Banach to tests of Lipschitz
constant at most $1/a$ on $C$. By Arzel\`a--Ascoli pass to a uniformly
convergent subsequence, retaining the corresponding $u_i$. Its limit
annihilates each $u_i$ since that vector is finitely supported.
Subtract the limit. We have biorthogonal tests tending to zero uniformly
on $C$ with Lipschitz constants at most $2/a$.

In case (1) use $D=E^*$. In either case approximate the tests on $C$
by smooth functions $g_i$ on $E$, vanishing at zero and depending on
finitely many functionals from $D$, so that
\begin{equation}\label{eq:ap}
       \|g_i\|_{\infty,C}\to0,\qquad
       \|Dg_i\|_\infty\le L,\qquad
       \langle g_i,u_i\rangle\ge 7/8
\end{equation}
for one $L\ge1$. Here $Dg_i$ denotes the Fr\'echet derivative.
For clarity, for every pair in a finite $r$-net containing zero take
a functional from $B_D$ attaining at least $c/2$ times their distance
in absolute value. Map to the finite $\ell_\infty$ space of these
coordinates. The projected data have Lipschitz constant at most
$4/(ac)$. Extend by the scalar infimum formula, convolve with a smooth
probability kernel of radius $r$, pull back and subtract the value at
zero. The uniform error on the net is at most $8r/(ac)$ and the
Lipschitz bounds control it on $C$. Take $r=r_i\to0$ small enough that the uniform error times the sum
of the absolute coefficients of $u_i$ is at most $1/8$. This proves \eqref{eq:ap}.

\emph{The oriented measure.}
Let $\Sigma=\{-1,1\}^{\N}$ with fair product probability $\mathbb P$ and
coordinate signs $\epsilon_i$. Put $S=\Sigma\times C$.
For each $n$ and each prefix of $n$ signs transport
$w_n=\sum_{i\le n}\epsilon_i u_i$ as a finite sum
$\sum_l a_l(\delta_{y_l}-\delta_{x_l})$ with $a_l\ge0$,
$x_l,y_l\in C$ and
$\sum_l a_l\|y_l-x_l\|=\|w_n\|\le B$.
Indeed on the finite support with zero adjoined the convex hull of the
normalized differences is the unit ball, by polarity and scalar
extension. Write $v_l=y_l-x_l$ and $c_l(t)=x_l+tv_l\in C$.
Choose one plan for each prefix, keeping it fixed on that cylinder.
Define $M_n\in C(S;E^*)^*$ and a positive measure $\sigma_n$ on $S$ by
\[
 \begin{aligned}
 M_n(H)&=\E_{\mathbb P}\sum_l a_l\int_0^1
                  H(\epsilon,c_l(t))[v_l]\,dt,\\
 \int_S\phi\,d\sigma_n&=\E_{\mathbb P}\sum_l a_l\|v_l\|\int_0^1
                  \phi(\epsilon,c_l(t))\,dt \qquad(\phi\in C(S)).
 \end{aligned}
\]
Thus $|M_n(H)|\le\int_S\|H\|\,d\sigma_n$ and $\sigma_n(S)\le B$.
Banach--Alaoglu on the product of the two weak-star compact balls
gives a common convergent subnet with limits $M,\sigma$. Then
$|M(H)|\le\int_S\|H\|\,d\sigma$ by continuity of the scalar integrand.
For a function $h(\epsilon,x)$ depending on the first $r$ signs and
continuously differentiable in $x$ on a neighborhood of $C$ with continuous derivative on $S$,
integration on segments and sign independence give
\begin{equation}\label{eq:M}
       M(D_xh)=\E_{\mathbb P}
               \Big\langle h(\epsilon,\cdot),\sum_{i\le r}\epsilon_i u_i
               \Big\rangle .
\end{equation}
Indeed the identity holds for every $M_n$ with $n\ge r$, since each
term with $i>r$ has mean zero. The subnet is eventually in this tail.
Tests are centred at zero when needed.

\emph{Why the limiting measure takes values in $E$.}
This step is needed only in case (1). The bound extends $M$ by density
to $L_1(\sigma;E^*)$, since scalar continuous functions are dense in
$L_1(\sigma)$ and simple functions are dense in the Bochner space.
For $b\in L_1(\sigma)$ define $m(b)\in E^{**}$ by
$m(b)(e^*)=M(be^*)$. Then $\|m(b)\|\le\int |b|\,d\sigma$.
Suppose $b$ is a cylinder in the signs and smooth cylindrical in $x$.
Apply \eqref{eq:M} to $h=b e^*(x)$. By the product rule
\[
 m(b)(e^*)=
 \E_{\mathbb P}\Big\langle b(\epsilon,\cdot)e^*(\cdot),
                 \sum_{i\le r}\epsilon_i u_i\Big\rangle
            - M\big(e^*(x)D_xb\big) .
\]
The first term as a function of $e^*$ is evaluation on an element
of $E$ by finite support. For the second term define the scalar
measure $\nu_b(A)=M(\ind_A D_x b)$. The extension to $L_1$ gives
countable additivity and $|\nu_b|\le\|D_xb\|_{\infty,S}\sigma$.
Approximating the coordinate $x$ uniformly by simple fields gives
\[
 M\big(e^*(x)D_xb\big)=e^*\Big(\int_S x\,d\nu_b\Big).
\]
The integral lies in $E$ because $C$ is compact. Thus $m(b)\in E$.
Scalar cylinders as above form a
unital separating algebra, hence are dense in $C(S)$ by
Stone--Weierstrass and then in $L_1(\sigma)$. Since the canonical
image of $E$ is closed, $m(b)\in E$ for every $b$. The measure $A\mapsto m(\ind_A)$ is countably additive in
norm and has variation at most $\sigma$ by the bound for $m$.
The RNP gives $v\in L_1(\sigma;E)$ such that
\begin{equation}\label{eq:vector}
            M(H)=\int_S H(\epsilon,x)[v(\epsilon,x)]\,d\sigma
                  \qquad (H\in C(S;E^*)).
\end{equation}
This follows first on simple fields and then by uniform approximation.

\emph{A subspace on which to control derivatives.}
In case (1) fix a simple $E$-valued $v_0$ with
$\int_S\|v-v_0\|\,d\sigma<1/(8(L+1))$, and let $Y$ be the
finite-dimensional span of its values. In case (2) put $Y=E$.
Write $\sigma_C$ for the second marginal of $\sigma$. For every
tail of indices and every $\alpha>0$, one can choose a finite set
$F$ in the tail and convex coefficients $\lambda_i$ on it such that
for $z=\sum_{i\in F}\lambda_i\epsilon_i g_i$ one has
\begin{equation}\label{eq:small}
  \int_C \E_{\mathbb P}\|D_x z|_Y\|\,d\sigma_C <\alpha .
\end{equation}
The expectation here uses independent signs at each fixed $x$.
For finite-dimensional $Y$ take equal coefficients on a long block.
For $Y\ne0$ fix a finite $1/2$-net $N$ of its unit sphere.
The norm is at most twice the maximum absolute value on $N$, and
the expected absolute value at each net point is at most $L/\sqrt{|F|}$
by orthogonality. Thus the integral is at most $2|N|BL/\sqrt{|F|}$.
For $Y=0$ it vanishes. In case (2) use Pisier's stability theorem
\cite[Corollary~II.11(b)]{Bom}, which excludes $\ell_1$ from
$L_2(\mathbb P\otimes\sigma_C;D)$. The fields $\epsilon_iDg_i(x)$
are strongly measurable with separable range and uniformly bounded
in this space. The norm of a linear combination is invariant under
changing coefficient signs. If zero were at positive distance from
the convex hull of a tail, normalizing the absolute coefficients to
sum to one would give a lower $\ell_1$ estimate on that tail, a
contradiction. Small convex combinations in $L_2$ give
\eqref{eq:small} by Cauchy--Schwarz.

\emph{Products and averaging.}
Choose positive $\xi_k\le1$ with $\sum_k\xi_k<1/32$.
Inductively choose successive blocks $F_k$ and functions $z_k$ as
above, and smooth cylindrical $d_k$ depending only on the signs in $F_k$, such that on $S$
\[
 \|D_xz_k|_Y\|\le d_k\le\|D_xz_k|_Y\|+\xi_k/B,\qquad
 \int_C \E_{\mathbb P}d_k\,d\sigma_C\le2\xi_k .
\]
Indeed use \eqref{eq:small} with $\alpha=\xi_k$ and approximate the
restricted norm from above. The derivatives have compact range at
this finite step. Finitely many evaluations on $B_Y$, including their
negatives and zero, approximate its norm uniformly from below.
A smooth maximum $\tau\log\sum_l\exp(t_l/\tau)$ differs from the
maximum by at most $\tau\log(\#\{l\})$. Adding the small error of the
finite norming set gives the required upper approximation.

Set $G_0=1$, $G_k=G_{k-1}(1-d_k/(2L))$, $h_k=G_{k-1}z_k$.
These products take values $0\le G_k\le1$ on $S$.
At each step start the block sufficiently far out that
\[
        B\|D_xG_{k-1}\|_{\infty,S}\|z_k\|_{\infty,S}\le\xi_k .
\]
This is possible by \eqref{eq:ap} since the preceding functions have
already been fixed. Put $\bar G_{k-1}(x)=\E_{\mathbb P}G_{k-1}(\epsilon,x)$.
Then
\begin{equation}\label{eq:decorrelate}
                M(D_x h_k)=\sum_{i\in F_k}\lambda_i
     \langle\bar G_{k-1}g_i,u_i\rangle
     =M(D_x(\bar G_{k-1}z_k)).
\end{equation}
To see this, expand the right side of \eqref{eq:M} for $h_k$. Each
summand from an index outside $F_k$ vanishes by averaging the current
block, since $z_k$ is centred and $G_{k-1}$ uses only earlier signs.
For $i\in F_k$ average the preceding signs first and then use
$\E_{\mathbb P}(\epsilon_i\epsilon_j)=\delta_{ij}$ in the current block.
This proves \eqref{eq:decorrelate} without any independence assumption
on $\sigma$. Also $M(D_xz_k)\ge7/8$ by the diagonal terms of
\eqref{eq:M}. Since
\[
 L\int_C(1-\bar G_{k-1})\,d\sigma_C
   \le \tfrac12\sum_{j<k}\int_C\E_{\mathbb P}d_j\,d\sigma_C
   \le \sum_{j<k}\xi_j ,
\]
the product rule, domination by $\sigma$ and \eqref{eq:decorrelate}
give
\[
\begin{aligned}
 |M(D_xz_k)-M(D_xh_k)|
 &\le L\int_C(1-\bar G_{k-1})\,d\sigma_C+
 B\|D_x G_{k-1}\|_{\infty,S}\|z_k\|_{\infty,S}\\
 &\le \sum_{j\le k}\xi_j .
\end{aligned}
\]
It follows that $M(D_xh_k)>3/4$.

On the other hand $\|D_xh_k\|_{\infty,S}\le L+1$ and pointwise
\[
 \sum_{k=1}^n\|D_xh_k|_Y\|
 \le\sum_{k=1}^n G_{k-1}d_k+\sum_k \xi_k/B
 \le 2L+1
\]
by telescoping. In case (2), $Y=E$, so
$\sum_{k\le n} M(D_xh_k)\le B(2L+1)$. In case (1), use
\eqref{eq:vector} and split $v=v_0+(v-v_0)$. The same sum is at most
$(2L+1)\int\|v_0\|\,d\sigma+n/8$. Both estimates contradict the lower
bound $3n/4$ for large $n$.
\end{proof}

\begin{corollary}\label{cor:lone}
The spaces $\F(\ell_1)$ and $\F(L_1[0,1])$ are not isomorphic, although
their duals are isomorphic. If a metric space embeds
bi-Lipschitzly into $Z^*$ for a Banach space $Z$ containing no copy
of $\ell_1$, its free space contains no linear copy of $c_0$.
\end{corollary}

\begin{proof}
For the last assertion take $E=Z^*$ and $D$ the canonical copy of
$Z$ in $Z^{**}$ in Theorem~\ref{th:positive}, and translate the image of the base point to zero. Linearize the
embedding and its inverse on the image. In particular take $Z=c_0$.
Together with Theorem~\ref{th:main} this separates the two free spaces.
This gives a negative answer for $p=1$ in \cite[Question~6]{CCD}.
The dual isomorphism follows from \cite[Theorem~3.3]{CCD} applied to
$L_1[0,1]$.
\end{proof}

\section{Finite measures and compact models}
\label{sec:scope}

\begin{corollary}\label{cor:dichotomy}
For a finite measure $\lambda$, the following conditions are equivalent.
\begin{enumerate}
\item The space $\F(L_1(\lambda))$ is isomorphically universal for
separable Banach spaces.
\item The space $\F(L_1(\lambda))$ contains a linear isomorphic copy of $c_0$.
\item Some set of positive measure for $\lambda$ is nonatomic.
\end{enumerate}
\end{corollary}
\begin{proof}
Here an atom is a positive-measure set admitting no decomposition into
two sets of positive measure. A nonatomic set contains no atom.
The first condition implies the second. Choose one representative
of each atom class modulo null sets. They are pairwise essentially
disjoint, so there are at most countably many by finiteness.
If their union has full measure, integrable
functions are constant almost everywhere on each atom, by considering
their rational level sets. Integrating over individual atoms then
embeds $L_1(\lambda)$ isometrically into $\ell_1$. Use
Corollary~\ref{cor:lone}. Otherwise the complement is nonatomic
and has positive measure.

Normalize on a nonatomic set of positive measure. Each measurable
piece can be halved in measure. Here is a short justification.
A positive piece has subsets of arbitrarily small positive measure,
by iterating the choice of the smaller part of a nontrivial split.
To reach half the original measure, successively add disjoint subsets
of the remainder, never exceeding the deficit and taking at least
half the supremum of the available measures below or equal to that
deficit. A positive limiting deficit would leave a fixed subset in
the final remainder of positive measure below the deficit. Every
step would then add at least half that fixed measure, a contradiction.
By recursive halving we obtain dyadic partitions. Sending dyadic
step functions to the corresponding functions on these partitions
defines a consistent isometry on a dense subspace of $L_1[0,1]$.
It extends to an isometric embedding, extended by zero off the chosen set and rescaled
by the reciprocal of its measure when returning to $\lambda$.
Theorem~\ref{th:main} and canonical inclusion prove the first condition.
\end{proof}

\begin{proposition}\label{prop:fat}
Let $A\subset C[0,1]$. Suppose there are increasing finite-dimensional
subspaces $V_k$ with dense union such that $A\cap V_k$ contains a
measurable set of positive Lebesgue measure in $V_k$ for every $k$.
Then $A$ does not embed bi-Lipschitzly into $L_1[0,1]$.
\end{proposition}
\begin{proof}
Every nonempty finite subset $D\subset V_k$ has a translated positive multiple
in $A$. Indeed, take a bounded measurable $B\subset A\cap V_k$ of
positive measure. By $L_1$ continuity of translations the measure of
$\bigcap_{d\in D}(B-hd)$ tends to that of $B$ as $h\downarrow0$.
If $A$ embeds with constants $a,b$, rescaling gives the same constants
for all finite subsets of $V_k$.

For fixed $n$ approximate $n$ disjoint norm-one continuous bumps to
within $1/(4n)$ by vectors of a common $V_k$. Sending the coordinate
vectors of $\ell_\infty^n$ to these approximants gives a linear operator
with lower and upper bounds $3/4$ and $5/4$, since the disjoint bumps
give an isometry and the operator norm of the perturbation is at most
$n/(4n)=1/4$.
Thus every finite subset of $\ell_\infty^n$ embeds into $L_1[0,1]$
with bounds $3a/4,5b/4$. Exhaust $\mathbb Q^n$ by finite sets containing
zero and take such maps vanishing at zero. Pass to a diagonal subsequence
on which the norms of all finite rational linear combinations of the
images converge, ignoring initial terms where a point is absent. This is possible since each combination has
eventually bounded norm by the upper bound and the common base point.
The limits define a seminorm on the rational vector space freely
generated by the points. Quotient by the kernel and complete, extending
rational scalars to real scalars by continuity. The map on the rational points sends each point to
its generator modulo the kernel. The distance bounds pass to the limit
by construction and give a bi-Lipschitz embedding of $\ell_\infty^n$
into this Banach space by completion.
The inequality
$(\kappa_n/n)\sum_{i=1}^n\|u_i\|\le \E\|\sum_i\epsilon_i u_i\|$
passes to the completion by finite averages and density. This is the
only target property used by the smoothing proof of
Lemma~\ref{lem:metric}. Hence $5b/(3a)\ge \kappa_n\ge\sqrt{n/3}$ for every $n$,
a contradiction.
\end{proof}

\section{Connections with earlier work}

The question of Dutrieux and Ferenczi \cite{DF} was reformulated
for Banach spaces in \cite[Question~1]{CDW}. The known sufficient
condition follows from Aharoni's theorem \cite{Ah} and the isometric
lifting theorem of Godefroy and Kalton \cite[Theorem~3.1]{GK}.
If $c_0$ embeds bi-Lipschitzly into $X$, every separable Banach space
$Y$ does so as a metric space. Linearization embeds $\F(Y)$ into
$\F(X)$, and the lifting embeds $Y$ into $\F(Y)$.

Godefroy and Ozawa \cite[Theorem~4 and its application]{GO} use averages
on a closed convex generating set, which can be chosen compact, and H\'ajek, Lancien and Perneck\'a
\cite[Theorem~2.1]{HLP} realize a separable space using a Cantor subset
of that space. Here the compactum lies in $L_1[0,1]$. Formula
\eqref{eq:read} recovers the $C(\Delta)$ data even though $\beta_XJ=0$.

Proposition~\ref{prop:fat} applies to any compact convex set
containing zero with dense linear span in $C[0,1]$. Take the spans of
finite prefixes of a dense sequence in the compactum, and inside
each span the convex hull of the prefix and zero. This hull has
nonempty relative interior. The same proposition applies to the Cantor
set in the proof of \cite[Theorem~2.1]{HLP} for $C[0,1]$. Each finite
prefix there is a product of Cantor sets of positive measure in
linearly independent coordinates, and the remaining coordinates may
be set to zero. Thus neither model can simply be embedded
bi-Lipschitzly into $L_1[0,1]$. Taking the closed convex hull of
our $K$ inside $L_1[0,1]$ preserves the universal free subspace by
inclusion.

The finite-dimensional splittings of \cite[Sections~2--4]{HL}
isolate a scalar direction while controlling errors transverse to it.
Here that separation is implemented by translations of a measure
on the kernel, with a uniform estimate on the entire unit ball
of each of the two subspaces. The order of the choices in Lemma~\ref{lem:split} and
the coupled second step of \eqref{eq:hold} give compatibility.
An ultrafilter projection of the kind used for dual spaces in
\cite[Section~5]{HL} does not by itself yield such an embedding.
In the notation of that construction write
$E=(\bigoplus_i V_i)_{\ell_1}$, $i=(F_i,r_i)$, and
$U:E^*\to Z^*$ for the tail limit. Here $V_i=\Span F_i$ for finite
subsets $F_i$ of a dense set in $Z$, all containing a fixed nonzero
point, and $r_i\in\N$. Order the pairs by inclusion and increasing
$r_i$. For an ultrafilter $\mathcal U$ containing every tail,
$(Uh)(z)=\lim_{i\to\mathcal U}h_i(z)$ on $\bigcup_i V_i$, using the
tail on which $z\in V_i$ and extending by continuity.
For nonzero $z^*\in Z^*$ put $h_i^n=\ind_{\{r_i\ge n\}}z^*|_{V_i}$.
Then $h^n\to0$ weak-star by dominated summation over the coordinates,
but $Uh^n=z^*$ for every $n$. Even after composition with $A^*$ for
a complemented embedding $A:E\to W$ with left inverse $B$, the map
$UA^*$ fails weak-star sequential continuity, as witnessed by
$B^*h^n$. By contrast $J^*$ above has the explicit adjoint section
$P^*$.

The oscillatory obstruction of \cite[Lemmas~4--5 and proof of Theorem~2]{HE} uses the
proper range of a matrix at almost every point for a
lower-dimensional target. In the present construction the new spaces
$H_j$ have increasing dimensions. A single finite-rank bound on
the target is unavailable. The finite prefix decomposition in
\cite[Lemma~3]{HH} gives an $\ell_1$-sum of finite-dimensional spaces
for the homogeneous example there. Our earlier terms are retained as
components of each later position, and \eqref{eq:coherent} is an
estimate for the difference of successive averages.

The exclusion argument of Section~\ref{sec:rnp} builds on
\cite{KP,HV} and on the compact reduction in \cite{ANPP}. The
products are used after restricting derivatives to a fixed subspace,
while the original norm controls a small error in an oriented measure.
This is separate from the Gaussian quotient representation and bidual
complementation results in \cite{CK}. In fact, the quotient
$Q:L_1(\Gamma;X)\to\F(X)$ of \cite[Theorem~B]{CK}, with
$X=L_1[0,1]$, $\Omega=X$ and a nondegenerate Gaussian probability
$\Gamma$ on $X$, cannot admit a bounded linear lift $T$ of $J$. If $QT=J$, then
$\|Tf\|\ge\|Jf\|/\|Q\|$ would embed $C(\Delta)$ into a scalar $L_1$
space by Fubini. Indicators of disjoint nonempty clopen sets give
isometric copies of $\ell_\infty^n$ in $C(\Delta)$ for all $n$.
This contradicts the lower bound in Lemma~\ref{lem:metric}, whose
proof works for every scalar $L_1$ space.

\subsection*{Scope of the claims}
The proof of Theorem~\ref{th:main} through Section~\ref{sec:finish}
is independent of all results from the cited preprints. The separate
Theorem~\ref{th:positive} uses compact reduction and, in case (2),
the stability theorem stated in \cite{Bom}. The comparisons in
Section~\ref{sec:tests} rely on the results cited there. The distortion bound in
Theorem~\ref{th:main} is elementary and is also consistent with
metric cotype \cite{MN}. Whether one can achieve $\|J\|\,\|P\|=1$ is left open here.

\section{Tests for the metric conclusion}\label{sec:tests}

\subsection*{What the barycentre detects}
Let $Y$ be a Banach space, let $T:C[0,1]\to\F(Y)$ be a bounded linear embedding and set
$S=\beta_Y T$. If $S$ is not weakly compact, Pe{\l}czy\'nski's theorem
on operators from $C(K)$ spaces (see \cite[Proposition~4.3 and the
preceding discussion]{Os}) gives a subspace isomorphic to $c_0$
on which $S$ is bounded below. Thus $Y$ even contains $c_0$ linearly.
A weakly compact $S$, on the other hand, is strictly singular, meaning that it
is bounded below on no infinite-dimensional closed subspace. Indeed,
if it were bounded below on such a subspace $U$, then $B_U$ would be
weakly compact, since $S(B_U)$ is convex and norm closed and the inverse
on the range is weakly continuous. By Eberlein--\v Smulian every sequence
in $B_U$ would have a weakly convergent subsequence. The Dunford--Pettis
property of $C[0,1]$ \cite[Section~1]{KKS} would make its image norm
convergent. The lower bound would give norm compactness of $B_U$, a
contradiction. The example in Section~\ref{sec:further} realizes $S=0$, even with
a complemented range for $T$.

\subsection*{Finite linear tests}
For $Y=(\bigoplus_{n\ge1}\ell_\infty^n)_{\ell_1}$ all the spaces
$\ell_\infty^n$ embed isometrically into $\F(Y)$. Use
$\D(\mu,\cdot)$ on the corresponding summand with any compactly
supported probability density, and apply $\beta_Y$ for the lower bound.
Yet $Y$ is the separable dual of
$(\bigoplus_n\ell_1^n)_{c_0}$ by coordinate duality. Thus
Theorem~\ref{th:positive} excludes $c_0$ from $\F(Y)$.
In this example even exact isometries at each finite stage cannot be
chosen compatibly under the standard coordinate inclusions, since a
compatible choice would extend to $c_0$ by completion.

\subsection*{A countable test and the role of small distances}
For any Banach space $Y$, bi-Lipschitz containment of $c_0$ is
equivalent to bi-Lipschitz containment of the single countable metric
space of finitely supported rational sequences with the supremum
distance. Indeed the latter is dense in $c_0$, and both bounds persist
under completion.

Consider the separable dual $Z$ and the embedding of
$\F(G)$ into $Z$ in Sar\i's construction \cite[Theorem~5]{Sa}, where
$G\subset c_0$ is the grid of finitely supported integer sequences.
Composing with the Dirac map embeds $G$ into $Z$ bi-Lipschitzly.
Every separable uniformly discrete metric space embeds into $Z$ with
a common distortion bound. By Aharoni's theorem first embed it into
$c_0$ with universal distortion. Rescale so distinct images are at
least two apart. Rounding each coordinate to a nearest integer gives
points of $G$ and changes distances by at most one. The resulting ratio
of new to old distances lies between $1/2$ and $3/2$. This applies to all countable connected graphs
with the shortest path metric, including trees and the interlacing graphs.
Nevertheless $\F(Z)$ contains no $c_0$ by Theorem~\ref{th:positive},
so $Z$ cannot contain $c_0$ bi-Lipschitzly by the known implication.

In particular failure of Kalton's property $\mathcal Q$ \cite{Ka}
is insufficient. Recall the concentration required by $\mathcal Q$ for
a Banach space. There is a constant $C$ independent of $k$ such that
any map from the $k$-element subsets of $\N$ with distances at most
one on interlacing pairs admits an infinite $M\subset\N$ on which the
distances for $\max A<\min B$, $A,B\subset M$, are at most $C$.
Here interlacing means that in the increasing enumerations
$a_1\le b_1\le a_2\le b_2\le\cdots\le a_k\le b_k$ or the reverse ordering
holds after exchanging the sets.

For each such $k$ and each $k$-element set $A\subset\N$ put
$x_A(j)=\#\{i\in A:i\ge j\}$. These points belong to $G$.
Interlacing pairs have distance at most one, whereas pairs with
$\max A<\min B$ have distance $k$. Such pairs occur in every infinite
subset of $\N$. After embedding in $Z$ and scaling by the reciprocal
of the upper Lipschitz bound, the edge bound remains one and
the latter distances grow at least linearly in $k$, violating
the concentration required by $\mathcal Q$. The same argument shows
that a bi-Lipschitz copy of $c_0$ always forces this failure.

\section*{Acknowledgments}

The present manuscript was generated exclusively by GPT-Astra 6.2
in response to a request to solve the problem. It has so far undergone almost no human revision, and the mathematical arguments have not been subjected to systematic independent verification.


\begin{thebibliography}{99}
\setlength{\itemsep}{2pt}
\raggedright
\bibitem{Ah}
I. Aharoni,
\emph{Every separable metric space is Lipschitz equivalent to a subset
of $c_0^+$}, Israel J. Math. \textbf{19} (1974), 284--291.

\bibitem{ANPP}
R.~J. Aliaga, C. No\^us, C. Petitjean and A. Proch\'azka,
\emph{Compact reduction in Lipschitz-free spaces},
Studia Math. \textbf{260} (2021), 341--359. \arx{2004.14250}.

\bibitem{AA}
S.~A. Argyros and A.~D. Arvanitakis,
\emph{A characterization of regular averaging operators and its
consequences}, Studia Math. \textbf{151} (2002), 207--226.
\href{https://www.impan.pl/shop/publication/transaction/download/product/90465}{Full text}.

\bibitem{Bom}
F. Bombal, \emph{On certain subsets of Bochner integrable functions
spaces}, Extracta Math. \textbf{6} (1991), 1--8.
\href{https://dialnet.unirioja.es/descarga/articulo/118312.pdf}{Full text}.

\bibitem{CCD}
L. Candido, M. C\'uth and M. Doucha,
\emph{Isomorphisms between spaces of Lipschitz functions},
J. Funct. Anal. \textbf{277} (2019), 2697--2727. \arx{1809.09957}.

\bibitem{CDW}
M. C\'uth, M. Doucha and P. Wojtaszczyk,
\emph{On the structure of Lipschitz-free spaces},
Proc. Amer. Math. Soc. \textbf{144} (2016), 3833--3846. \arx{1505.07209v4}.

\bibitem{CK}
M. C\'uth and O.~F.~K. Kalenda,
\emph{Lipschitz-free spaces over separable Banach spaces and their
complementability in the bidual}, preprint (2026). \arx{2610.21818}.

\bibitem{DF}
Y. Dutrieux and V. Ferenczi,
\emph{The Lipschitz free Banach spaces of $C(K)$-spaces},
Proc. Amer. Math. Soc. \textbf{134} (2006), 1039--1044.

\bibitem{GK}
G. Godefroy and N.~J. Kalton, \emph{Lipschitz-free Banach spaces},
Studia Math. \textbf{159} (2003), 121--141.
\href{https://doi.org/10.4064/sm159-1-6}{doi:10.4064/sm159-1-6}.

\bibitem{GO}
G. Godefroy and N. Ozawa, \emph{Free Banach spaces and the approximation
properties}, Proc. Amer. Math. Soc. \textbf{142} (2014), 1681--1687.
\arx{1201.0847}.

\bibitem{HLP}
P. H\'ajek, G. Lancien and E. Perneck\'a,
\emph{Approximation and Schur properties for Lipschitz free spaces over
compact metric spaces}, Bull. Belg. Math. Soc. Simon Stevin \textbf{23}
(2016), 63--72. \arx{1507.02701}.

\bibitem{HE}
S. Hamad, \emph{The dimension of a Euclidean space is determined by the
isomorphic structure of its Lipschitz-free space}, preprint (2026).
\hexp{2611.01083v1}.

\bibitem{HH}
S. Hamad, \emph{A compact homogeneous metric space whose Lipschitz-free
space does not contain its countable $\ell_1$-sum}, preprint (2026).
\hexp{2611.01383v1}.

\bibitem{HV}
S. Hamad, \emph{Pe{\l}czy\'nski's property $(V^*)$, weak sequential
completeness, and copies of $c_0$ in Lipschitz-free spaces},
preprint (2026). \hexp{2612.01154v1}.

\bibitem{HL}
S. Hamad, \emph{$\Lip_0(X)$ and $\Lip_0(Y)$ are isomorphic for
infinite-dimensional Banach spaces of the same density},
preprint (2026). \hexp{2612.01241v1}.

\bibitem{Kau}
P.~L. Kaufmann, \emph{Products of Lipschitz-free spaces and applications},
Studia Math. \textbf{226} (2015), 213--227.
\href{https://arxiv.org/abs/1403.6605}{arXiv:1403.6605}.

\bibitem{KP}
T. Kochanek and E. Perneck\'a,
\emph{Lipschitz-free spaces over compact subsets of superreflexive spaces
are weakly sequentially complete}, Bull. Lond. Math. Soc. \textbf{50}
(2018), 680--696. \arx{1703.07896}.

\bibitem{MN}
M. Mendel and A. Naor, \emph{Metric cotype}, Ann. of Math. (2)
\textbf{168} (2008), 247--298. \arx{math/0506201}.

\bibitem{KKS}
M. Ka\v cena, O.~F.~K. Kalenda and J. Spurn\'y,
\emph{Quantitative Dunford--Pettis property}. \arx{1110.1243}.

\bibitem{Ka}
N.~J. Kalton, \emph{Coarse and uniform embeddings into reflexive spaces},
Quart. J. Math. \textbf{58} (2007), 393--414.
\href{https://doi.org/10.1093/qmath/ham018}{doi:10.1093/qmath/ham018}.

\bibitem{Os}
M.~I. Ostrovskii,
\emph{Total subspaces in dual Banach spaces which are not norming over
any infinite dimensional subspace}. \arx{math/9303204}.

\bibitem{Sa}
B. Sar\i, \emph{A coarse-Lipschitz embedding of $c_0$ into a separable
dual Banach space}, preprint (2026). \arx{2608.04117}.
\end{thebibliography}
\end{document}